\documentclass[11pt]{article}
\usepackage[a4paper,margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{graphicx,booktabs,longtable,array}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfauthor={},pdfcreator={},pdfproducer={},pdftitle={Every Simple Directed Graph Has a Signed Lyapunov Minor That Is a Sum of Squares in Every Cholesky Order},
pdfsubject={Polynomial certificates and a sharp singular value bound for graphical continuous Lyapunov models},
pdfkeywords={Lyapunov models, sums of squares, skew matrices, identifiability, Lean}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\theoremstyle{remark}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}

\newcommand{\tr}{\operatorname{tr}}
\newcommand{\diag}{\operatorname{diag}}

\newcommand{\SOS}{\operatorname{SOS}}
\newcommand{\HH}{\mathcal H}
\newcommand{\CC}{\mathcal C}
\newcommand{\UU}{\mathcal U}

\newcommand{\dd}{\binom p2}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}

\title{\Large Every Simple Directed Graph Has a Signed Lyapunov Minor\\
That Is a Sum of Squares in Every Cholesky Order}
\author{}
\newcommand{\PalomarID}{}
\date{13 December 2026}
\begin{document}
\maketitle
\begin{abstract}
After Proposition~31 of \emph{Identifiability in Continuous Lyapunov Models},
Dettling et al.\ ask whether the polynomial sum-of-squares certificate extends
to simple directed graphs in every dimension. We prove that it does.
Choose one missing direction per unordered pair of vertices and fix the row order. In every Cholesky order, the same
sign makes the resulting maximal minor a sum of squares of polynomials
over $\Q$ in the entries of the lower factor. The signed minor is strictly
positive at every invertible real lower factor. The proof uses a trace identity and a bordered matrix.
In dimension $p\ge2$, if $\mu I\preceq\Sigma\preceq h\mu I$ with $\mu>0$ and $h\ge1$, the
selected square submatrix has least singular value at least $2\mu/\sqrt{h+3}$.
For each fixed tournament on at least three vertices, some covariance in this interval attains equality.
Both results are formalized in Lean.
\end{abstract}

\section{From the Lyapunov equation to a polynomial certificate}
Suppose we know the stationary covariance $\Sigma$ and the diffusion
covariance $Q$, both positive definite. Can we recover the drift matrix $M$ uniquely? We know which
interactions the graph allows, and the drift must satisfy the continuous
Lyapunov equation
\begin{equation}\label{eq:lyap}
 M\Sigma+\Sigma M^\top+Q=0.
\end{equation}
An arc $i\to j$ permits $M_{ji}$
to be nonzero. A missing arc, or \emph{non-arc}, forces $M_{ji}=0$.
We include all loops and call a directed graph \emph{simple} if no two
distinct vertices are joined in both directions.

\paragraph{The unknown skew matrix.}
Multiplying \eqref{eq:lyap} on both sides by $\Sigma^{-1}$ fixes the
symmetric part of $\Sigma^{-1}M$. Its skew part $B$ is free, so
\[
 M=-\tfrac12 Q\Sigma^{-1}+\Sigma B,\qquad B^\top=-B.
\]
Each non-arc $(i,j)$ therefore gives one equation
$(\Sigma B)_{ji}=\tfrac12(Q\Sigma^{-1})_{ji}$.
This explains why $Q$ drops out of the rank test. It enters only the
right-hand side.

On $p\ge1$ vertices there are $d=\dd$ unknowns. Write
$E^{kl}=e_k e_l^\top-e_l e_k^\top$ for $k\ne l$ and
$B(b)=\sum_{k<l}b_{kl}E^{kl}$. The coefficient matrix is
\begin{equation}\label{eq:bivector}
 H_G(\Sigma)_{(i,j),(k,l)}
 =(\Sigma E^{kl})_{ji}
 =\delta_{il}\Sigma_{jk}-\delta_{ik}\Sigma_{jl}.
\end{equation}
This is equation~(12) of Dettling et al.~\cite{dettling}. For compatible
data the drift is unique exactly when $H_G(\Sigma)$ has column rank $d$.
There may be more equations than unknowns, so we look for $d$ rows
whose square submatrix has nonzero determinant. We call the determinant of any
$d$-row submatrix a \emph{Lyapunov minor} and allow a fixed sign
to account for the row order.

\paragraph{The sum-of-squares question.}
Dettling et al.\ proved global identifiability in their Theorem~32.
After Proposition~31 they asked a stronger algebraic question. Can the
determinant itself, up to sign, be written as a sum of squares (SOS)
of polynomials in the Cholesky entries? Their computations covered
$p\le4$ and all but two five-vertex types.

Let $L$ be lower triangular with independent entries $l_{ij}$ for
$j\le i$. Write $\mathcal P=\Q[l_{ij}:1\le j\le i\le p]$ and
$\SOS(\mathcal P)$ for finite sums of squares in this ring. A
\emph{Cholesky order} assigns the rows of $L$ to the original vertex
labels by a permutation matrix $P$, giving $\Sigma=PLL^\top P^\top$.
The columns in \eqref{eq:bivector} keep their original labels throughout.

\begin{theorem}[All dimensions and all Cholesky orders]\label{thm:main}
Let $G$ be a simple directed graph. Choose, once and for all, one
non-arc from each unordered pair, in a fixed row order $J$. There is
a sign $s\in\{1,-1\}$ such that for every permutation matrix $P$,
\begin{equation}\label{eq:main}
 s\det H_G(P L L^\top P^\top)_{J,\cdot}\in\SOS(\mathcal P).
\end{equation}
For each $P$ the signed polynomial is strictly positive whenever $L$ is real and
$\det L\ne0$. In particular, the identity Cholesky order ($P=I$) suffices.
\end{theorem}

Such a choice is always possible because $G$ has no directed two-cycle.
Retain the direction opposite each chosen non-arc. This completes $G$ to
a \emph{tournament} $T$, with exactly one arc per unordered pair.
Every completion works. Changing the Cholesky order changes the
substitution for $\Sigma$ while $J$ and $s$ stay fixed.

\paragraph{Why one row per pair?}
On three vertices with only loops, the rows $(1,2),(2,1),(1,3)$ use
both directions of $\{1,2\}$ and omit $\{2,3\}$. In column order
$12,13,23$ their determinant is
$\Sigma_{13}(\Sigma_{22}\Sigma_{33}-\Sigma_{23}^2)$.
It equals $t$ on the positive definite family
$\Sigma=I+t(e_1e_3^\top+e_3e_1^\top)$, $|t|<1$, so no fixed sign works.
At $p=1$ the empty determinant is $1$. For $p\ge2$ the polynomial
identity still holds at singular factors, but $L=0$ gives zero.

\paragraph{Proof idea.}
For each pair we can read either a signed lower entry or an upper
entry of $B\Sigma$. Taking all signed lower entries gives a matrix $\CC$ with
determinant $m(L)^2$, where $m(L)=\prod_i l_{ii}^{p-i}$. Taking all
upper entries gives $\UU$. The key observation in Section~3 is that
$2(\CC b)^\top(\UU b)$ is a sum of squares. In Section~4 we border
$\CC^\top\UU$ with rows and columns that encode the chosen directions.
The quadratic form remains a sum of squares and the determinant is
$m(L)^2$ times the signed minor. We cancel each factor $l_{ii}$ of
$m(L)$ from every polynomial being squared. Section~5 bounds the
least singular value of the selected matrix.

\section{Transitive tournament coordinates}
\subsection{The two transitive tournaments}
Set $N=B\Sigma$ and use the signed lower entries
\begin{equation}\label{eq:w}
 w_{ij}=-N_{ji},\qquad i<j.
\end{equation}
Let $\CC_p(\Sigma)$ and $\UU_p(\Sigma)$ be the coefficient matrices for
$b\mapsto w$ and $b\mapsto(N_{ij})_{i<j}$, respectively. Symmetry of $\Sigma$
and skew-symmetry of $B$ give $(\Sigma B)_{ij}=-(B\Sigma)_{ji}$, so $\CC$
is the forbidden-entry matrix for the transitive tournament $i\to j$
whenever $i<j$. Reversing all its arcs gives $\UU$ after negating
each row. We suppress $p$ and $\Sigma$ when they are clear. In entries,
\begin{align}\label{eq:CU}
 \CC_{(i,j),(k,l)}&=\delta_{jl}\Sigma_{ik}-\delta_{jk}\Sigma_{il},\\
 \UU_{(i,j),(k,l)}&=\delta_{ik}\Sigma_{lj}-\delta_{il}\Sigma_{kj}.
\end{align}
In particular, both matrices equal the identity at $\Sigma=I$.

\begin{lemma}[Transitive pivot]\label{lem:pivot}
Let $\Sigma_{[r]}$ denote the leading $r\times r$ block of any square matrix $\Sigma$.
Order pairs $(i,j)$ with $i<j$ by increasing $j$, then $i$ (colexicographic order). Then
\begin{equation}\label{eq:pivotrec}
 \det\CC_{p+1}(\Sigma)
 =\det\CC_p(\Sigma_{[p]})\det\Sigma_{[p]}.
\end{equation}
Consequently
\begin{equation}\label{eq:pivotprod}
 \det\CC_p(\Sigma)=\prod_{r=1}^{p-1}\det\Sigma_{[r]},\qquad
 \det\CC_p(L L^\top)=\prod_{i=1}^{p}l_{ii}^{2(p-i)}=m(L)^2.
\end{equation}
\end{lemma}
\begin{proof}
Group all pairs not involving the last vertex first, followed by
$(1,p+1),\ldots,(p,p+1)$. Formula~\eqref{eq:CU} gives the block matrix
\[
 \CC_{p+1}(\Sigma)=
 \begin{pmatrix}\CC_p(\Sigma_{[p]})&*\\0&\Sigma_{[p]}\end{pmatrix}.
\]
In row $(i,p+1)$ both Kronecker deltas in the formula for $\CC$
vanish if $l\le p$. For $l=p+1$ the coefficient of column
$(k,p+1)$ is $\Sigma_{ik}$. These are the two lower blocks.
Block triangularity proves~\eqref{eq:pivotrec}, starting with the empty
determinant $\det\CC_1=1$. If $L$ is lower triangular, its first $r$ rows use
only its first $r$ columns. Hence $\Sigma_{[r]}=L_{[r]}L_{[r]}^\top$ and
$\det\Sigma_{[r]}=\prod_{i\leq r}l_{ii}^2$. Interchanging the products proves
the second formula in~\eqref{eq:pivotprod}.
\end{proof}

\subsection{Choosing the rows}

Write $H_T(\Sigma)$ for the selected $d\times d$ submatrix of
$H_G(\Sigma)$ with its rows in colexicographic pair order. Index a pair by $a=(i,j)$.
For $i<j$ write $\varepsilon_{ij}=1$ if $i\to j$ is an arc of $T$, and
$\varepsilon_{ij}=0$ otherwise. Normalize the selected row to read
$w_{ij}$ in the first case and $N_{ij}$ in the second. Relative to
\eqref{eq:bivector}, the chosen forbidden row is $(j,i)$ with sign $+1$,
or $(i,j)$ with sign $-1$, respectively. Thus
\begin{equation}\label{eq:normH}
 \HH_T{}_{a,\cdot}=
 \begin{cases}\CC_{a,\cdot},&\varepsilon_a=1,\\
 \UU_{a,\cdot},&\varepsilon_a=0.
 \end{cases}
\end{equation}
The product of these row signs is a constant $\eta_T\in\{1,-1\}$.
In particular, $\det\HH_T=\eta_T\det H_T$ for the indicated row order.

\section{Trace energy}

\begin{lemma}[Trace energy]\label{lem:trace}
For lower triangular $L$, skew $B$, $\Sigma=L L^\top$ and $N=B\Sigma$,
\begin{equation}\label{eq:trace}
 2\sum_{i<j}(-N_{ji})N_{ij}
 =\norm{L^\top B L}_F^2+\sum_i N_{ii}^2.
\end{equation}
The identity holds over any commutative coefficient ring when squared norms
are read as sums of entrywise squares.
\end{lemma}
\begin{proof}
The matrix $L^\top B L$ is skew. Cyclicity of trace gives
\[
 \tr(N^2)=\tr((L^\top B L)^2)=-\sum_{i,j}(L^\top B L)_{ij}^2.
\]
On the other hand,
$\tr(N^2)=\sum_i N_{ii}^2+2\sum_{i<j}N_{ij}N_{ji}$.
Rearrange. Neither nonsingularity nor a positive definiteness hypothesis
is used in this polynomial identity.
\end{proof}

In the notation of Section~2 the left side of \eqref{eq:trace} is
$2(\CC b)^\top(\UU b)=2b^\top\CC^\top\UU b$.
Each term on the right is the square of a linear form in $b$.
Thus we already have a polynomial Gram representation of the quadratic
form we will place inside the border.

\section{From the trace identity to a determinant certificate}
The bordered matrix $Z$ in Section~4.3 will satisfy
$\det Z=m(L)^2\det\HH_T$. We need two facts. Section~4.1 explains
how to remove $m(L)^2$ from an SOS. Section~4.2 explains why an SOS
for the quadratic form of $Z$ gives one for its determinant.

\subsection{Coordinate saturation}
\begin{lemma}[Coordinate-square saturation]\label{lem:saturation}
Let $x$ be one coordinate of a polynomial ring over $\Q$ or $\R$.
Then $x^2 f$ is SOS if and only if $f$ is SOS. More generally, if a polynomial
$f$ is a sum of squares of Laurent polynomials whose denominators are
monomials in a specified set of coordinates, each Laurent summand is itself
a polynomial. In particular $f$ is polynomial SOS over the same field.
\end{lemma}
\begin{proof}
Suppose $x^2 f=\sum_\nu q_\nu^2$. Set $x=0$ and evaluate the other coordinates
at arbitrary real values. Every square is nonnegative and their sum is zero,
so every $q_\nu|_{x=0}$ is the zero polynomial. Over $\Q$ we use its embedding
in $\R$. Vanishing on all real points gives the same divisibility
over $\Q$. Hence $q_\nu=x r_\nu$, and cancellation in the polynomial domain
gives $f=\sum_\nu r_\nu^2$. The converse is immediate.

For the Laurent assertion, choose a common coordinate monomial $D$ clearing
all denominators. Apply the same argument successively to every coordinate
factor in $D$, with its multiplicity. It forces each numerator to be
divisible by $D$ itself. This proves regularity of each summand as well as
SOS existence. Only finitely many coordinates occur in a given identity.
\end{proof}

Here every factor of $m(L)$
is a coordinate, so the lemma applies successively to all of them.

\subsection{Determinants of Gram and alternating matrices}
Throughout this subsection a rational algebra means a commutative
$\Q$-algebra. We start with an alternating matrix $K$ ($K^\top=-K$),
add a diagonal of sums of squares, then use a block matrix to handle a general
Gram term $F^\top F$.

\begin{lemma}[Universal alternating determinant]\label{lem:alt}
If $A$ is any rational algebra and $K\in\operatorname{Mat}_{n\times n}(A)$
is alternating, then $\det K$ is SOS in $A$.
\end{lemma}
\begin{proof}
Prove the assertion first for the universal alternating matrix over the
polynomial ring in its independent upper entries. Induct by steps of two.
The empty determinant is $1$ and the one-dimensional determinant is $0$.
For $n\geq2$, select one universal entry $x$ and put its two indices last.
The lower-right block is
$D=\left(\begin{smallmatrix}0&x\\-x&0\end{smallmatrix}\right)$ with
$\det D=x^2$. In the ring localized at $x$, write the full matrix as
$\left(\begin{smallmatrix}C&B\\-B^\top&D\end{smallmatrix}\right)$.
Its determinant is
\[
 x^2\det(C+B D^{-1}B^\top).
\]
The Schur complement remains alternating, since $D^{-1}$ is alternating.
The inductive hypothesis makes its determinant SOS in the localized rational
algebra. Multiplication by $x^2$ preserves SOS. Coordinate saturation descends
the universal determinant to the original polynomial ring. Finally specialize
the universal entries to those of $K$ in $A$. This specialization is performed
\emph{after} descent, so no entry of the given matrix needs to be a unit.
\end{proof}

The classical Pfaffian identity gives a shorter route to
Lemma~\ref{lem:alt}. In even size the determinant is a single square,
and in odd size it vanishes. The induction above also yields a single
square by descending the individual root at each step.

\begin{lemma}[Alternating plus an SOS diagonal]\label{lem:diag}
If $K$ is alternating over a rational algebra and every $d_i$ is SOS, then
$\det(K+\diag(d))$ is SOS.
\end{lemma}
\begin{proof}
Induct on the matrix size and then on the set of nonzero diagonal updates.
Lemma~\ref{lem:alt} starts the inner induction. A single update
at index $i$ satisfies the exact cofactor identity
\[
 \det(M+d_i e_i e_i^\top)=\det M+d_i\det M_{\widehat i,\widehat i}.
\]
Here $M_{\widehat i,\widehat i}$ deletes row and column $i$.
Every principal submatrix is again alternating plus an SOS diagonal, of
smaller size. Both terms are SOS by the two induction hypotheses, and sums
and products of SOS elements remain SOS.
\end{proof}

\begin{lemma}[Gram plus alternating]\label{lem:gram}
For every $F\in\operatorname{Mat}_{m\times n}(A)$ and alternating
$K\in\operatorname{Mat}_{n\times n}(A)$ over a rational algebra,
\begin{equation}\label{eq:gramsos}
 \det(F^\top F+K)\in\SOS(A).
\end{equation}
Consequently $2v^\top Rv=\norm{Fv}^2$ for every $v\in A^n$ implies
$\det R\in\SOS(A)$.
\end{lemma}
\begin{proof}
The block matrix
\[
 \begin{pmatrix}I_m&F\\-F^\top&K\end{pmatrix}
 =\begin{pmatrix}0&F\\-F^\top&K\end{pmatrix}+\diag(1,\ldots,1,0,\ldots,0)
\]
has SOS determinant by Lemma~\ref{lem:diag}. Taking the Schur complement of $I_m$
gives $\det(K-(-F^\top)I_m^{-1}F)=\det(F^\top F+K)$.
For the consequence, polarization gives $R+R^\top=F^\top F$.
Thus $2R=F^\top F+K$ with $K=R-R^\top$, so $2^n\det R$ is SOS.
For a positive integer $c$, the scalar $1/c$ is a sum of $c$ copies
of $(1/c)^2$. Multiplying by this SOS with $c=2^n$ finishes the proof.
\end{proof}

\subsection{Completion of the proof}
\begin{proof}[Proof of Theorem~\ref{thm:main}]
Fix the completion and start in the identity order. Let $D$ be diagonal,
with a one where the row comes from $\CC$ and a zero elsewhere. Thus
$\HH_T=D\CC+(I-D)\UU=\UU-D(\UU-\CC)$.
Encode the row choices in the following $2d\times 2d$ bordered matrix
\[
 Z=\begin{pmatrix}\CC^\top\UU&\CC^\top D\\
                   -D\CC&I-D\end{pmatrix}.
\]
The off-diagonal blocks are negative transposes, so their contributions cancel. For $z=(b,y)$,
Lemma~\ref{lem:trace} gives
\[
 2z^\top Zz=\norm{L^\top B(b)L}_F^2+
       \sum_i (B(b)\Sigma)_{ii}^2+2\norm{(I-D)y}_2^2 .
\]
All terms are squares of linear forms in $z$ with polynomial coefficients,
with the last group counted twice to keep the coefficients rational.
Polarization and Lemma~\ref{lem:gram}
give an SOS for $\det Z$. To identify it, factor
$\diag(\CC^\top,I)$ on the left. In the remaining matrix add $D$ times
the first block row to the second. Since $D^2=D$, this gives
\[
 \det Z=\det\CC\,
 \det\begin{pmatrix}\UU&D\\D(\UU-\CC)&I\end{pmatrix}
 =m(L)^2\det\HH_T .
\]
The last equality takes the Schur complement of the lower-right $I$,
leaving $\UU-D(\UU-\CC)=\HH_T$. Lemma~\ref{lem:saturation} cancels $m(L)^2$ one coordinate at a time.
This proves polynomial SOS without evaluating an inverse of $\CC$.

\smallskip
\noindent\emph{Strict positivity.} Suppose $\HH_T b=0$ at an invertible real $L$.
For each pair one of $N_{ij},N_{ji}$ vanishes. The left side of
\eqref{eq:trace} is therefore zero. The right side
then forces $L^\top B L=0$ and thus $B=0$, so $b=0$. The square matrix
$\HH_T$ is nonsingular. Its determinant is nonnegative by SOS, and is
therefore strictly positive. The same row sign works at all invertible
specializations, including lower factors with negative diagonal entries.

\smallskip
\noindent\emph{Why the sign survives a change of order.}
Let $\sigma_J$ be the sign of the permutation that puts the given
rows into pair order, so $\det H_T(\Sigma)=\sigma_J\det H_G(\Sigma)_{J,\cdot}$.
It remains to track the sign $\eta_T$ under vertex relabeling.

For each forbidden row $(r,s)$ use the opposite arc $(s,r)$ to
label the corresponding column, with skew basis element $E^{sr}$.
Call the resulting matrix $\widetilde H_T$. For a pair $i<j$, its
column is unchanged if $i\to j$ and negated if $j\to i$, since
$E^{ji}=-E^{ij}$. These are exactly the signs used on the \emph{rows}
in \eqref{eq:normH}. Moving them to columns preserves the determinant,
so
\[
 \det\widetilde H_T(\Sigma)=\eta_T\det H_T(\Sigma)=\det\HH_T(\Sigma).
\]

Write $Pe_u=e_{\pi(u)}$ and define $T'$ by $u\to v$ in $T'$ precisely
when $\pi(u)\to\pi(v)$ in $T$. Since
$PE^{uv}P^\top=E^{\pi(u)\pi(v)}$, relabeling takes each forbidden row
and its opposite column to the same new pair position. With $\Pi$ the
induced permutation matrix on pairs, we obtain
\[
 \widetilde H_T(P\Sigma P^\top)=\Pi\widetilde H_{T'}(\Sigma)\Pi^\top.
\]
The two permutation signs cancel. Setting $\Sigma=LL^\top$ now gives
\[
 (\sigma_J\eta_T)\det H_G(PLL^\top P^\top)_{J,\cdot}
 =\det\HH_{T'}(LL^\top).
\]
The identity-order proof applies to $T'$, including strict positivity.
Thus $s=\sigma_J\eta_T$ depends only on the original rows and their order.
\end{proof}

\section{A sharp bound from the covariance spectrum}\label{sec:spectral}
Theorem~\ref{thm:main} shows that $H_T(\Sigma)$ is nonsingular for
$\Sigma\succ0$. How small can its least singular value be if we know
only an interval containing the eigenvalues of $\Sigma$? Row signs and
permutations preserve singular values, so we may work with $\HH_T$.
\begin{theorem}\label{thm:spec}
Suppose $p\ge2$, $\mu>0$, $h\ge1$ and
$\mu I\preceq\Sigma\preceq h\mu I$. For every tournament $T$,
\[
 \sigma_{\min}(H_T(\Sigma))\ \ge\ g_*:=\frac{2\mu}{\sqrt{h+3}} .
\]
For every $p\ge3$ and every fixed $T$, some $\Sigma$ in the stated
interval attains equality.
\end{theorem}
\begin{proof}
If $h=1$, then $\Sigma=\mu I$ and $\HH_T=\mu I$. For $h>1$ put
$c=h+1$, $B=B(x)$ and $N=B\Sigma$. Write $u=\HH_T x$ and let $z$
collect the unused entry of each pair. Since $u_{ij},z_{ij}$ are
$-N_{ji},N_{ij}$ in some order,
\[
 \norm N_F^2=\norm u_2^2+\norm z_2^2+\sum_i N_{ii}^2,\qquad
 \tr(N^2)=\sum_i N_{ii}^2-2u^\top z.
\]
We estimate the same quantity $A=4\norm N_F^2+2c\tr(N^2)$ in two ways.
Completing the square in the unused entries gives
\[
 A+(c^2-4)\norm u_2^2
 =\norm{2z-cu}_2^2+(4+2c)\sum_iN_{ii}^2\ge0.
\]
For the other direction set $X=\Sigma-\mu I$ and $Y=h\mu I-\Sigma$.
These matrices commute and are positive semidefinite. Substitute
$\Sigma=\mu I+X$ and use $B^\top=-B$ and $X^2-(c-2)\mu X=-XY$ to get
\[
 A+2\mu^2(c-2)\norm B_F^2
 =-4\tr(BXYB^\top)+2c\tr(BXBX)\le0.
\]
Indeed $XY$ is positive semidefinite, and the last trace is
$-\norm{X^{1/2}BX^{1/2}}_F^2$. Eliminating $A$ gives
\[
 (c^2-4)\norm u_2^2\ge 2\mu^2(c-2)\norm B_F^2
 =4\mu^2(c-2)\norm x_2^2.
\]
Divide by $c-2=h-1>0$ and use $c+2=h+3$.

\smallskip
\noindent\emph{Attaining equality.}
Every tournament on at least three vertices contains a directed path
of length two. Indeed, any three vertices form a cycle or a transitive
triple. Label a path $2\to1\to3$. On these vertices put
\[
 a=\frac1{\sqrt{h+3}},\qquad b=\sqrt{1-a^2},\qquad
 v=(0,a,b)^\top,\qquad \Sigma=\mu(I+(h-1)vv^\top).
\]
Since $v$ is a unit vector, $\Sigma$ has eigenvalues $\mu,\mu,h\mu$.
In column order $12,13,23$ take $x=(-(h+1)a,2b,0)^\top$. Then
$Bv=e_1$, so $N=\mu(B+(h-1)e_1v^\top)$. In particular,
\[
 N_{12}=-2\mu a,\qquad -N_{31}=2\mu b,\qquad N_{23}=N_{32}=0.
\]
The path fixes the first two readings. Either orientation of the third
pair gives zero. Thus $\norm u_2^2=4\mu^2$ and $\norm x_2^2=h+3$.
Extending $\Sigma$ by a block $\mu I$ and $B$ by zeros leaves these
lengths unchanged, whatever the remaining arcs. Relabeling back to
the original vertices preserves both lengths.
\end{proof}

For $p=2$ the single normalized reading is a diagonal entry of $\Sigma$,
so the optimal uniform bound is $\mu$, attained at $\Sigma=\mu I$.

\section*{Formal verification and authorship}
The \href{https://github.com/lixiviant-ai/palomar-lyapunov-sos/tree/b187df408327009a5db6eaa27a35f07b4acda681}{Lean 4.35 sources (\texttt{b187df408327})} use Mathlib 4.35. The top-level theorems
use the entries in \eqref{eq:bivector} and one rational indeterminate
per lower triangular position. The theorem \texttt{\small fixed\_\allowbreak{}minor\_\allowbreak{}all\_\allowbreak{}orders}
constructs the rows and sign before quantifying over Cholesky orders.
The theorem \texttt{\small prescribed\_rows} starts with any row list satisfying
Theorem~\ref{thm:main}. Both keep the original skew columns.

Lean also checks the pivot products, trace identity, determinant
lemmas, coordinate cancellation and relabeling argument. For the spectral
bound, \texttt{\small prescribed\_\allowbreak{}condition} gives the squared norm bound
for the original unsigned matrix. The proof of \texttt{\small orientation\_\allowbreak{}sharp\_\allowbreak{}all}
constructs an equality witness for each fixed tournament on at least
three vertices. The identifiability theorem of Dettling et al.\ is background.

\paragraph{Authorship and AI use.}
The contributor directed the research. GPT-6.3 Astra and Gemini Neon assisted with the proofs, computations, manuscript and Lean 4.35 formalization, including the border argument and the order and conditioning results. No independent human
statement review or peer review is claimed.
\ifx\PalomarID\empty\else Palomar record \PalomarID.\fi

\end{document}